\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black,pdfauthor={Tyler Wildberger},pdftitle={Cross-Repository Formal Statement Auditing Across December 2026 Lean 4 Releases}]{hyperref}
\newcommand{\code}{\path}
\newtheorem{theorem}{Theorem}[section]

\title{\textbf{Cross-Repository Formal Statement Auditing:\\Machine-Checked Equivalences and Divergence Witnesses Across December 2026 Lean 4 Releases}}

\author{Tyler Wildberger\\
\small Independent Researcher, Brooklyn, NY\\
\small ORCID: \href{https://orcid.org/0009-0004-8896-0539}{\texttt{0009-0004-8896-0539}} \quad\textperiodcentered\quad \href{https://twildberger.ai}{\texttt{https://twildberger.ai}}}

\date{December 18, 2026}

\begin{document}
\maketitle

\begin{abstract}
Kernel acceptance of a \texttt{sorry}-free Lean~4 proof certifies that a proof term inhabits its declared type, not that two repositories' formal declarations of a named conjecture coincide or match the accompanying mathematical prose. In December 2026, multiple large-scale Lean~4 developments landed publicly across independent groups---including \texttt{anthropics/formal-math} (6 packages), \texttt{openai/math} (253 documented families spanning 717 \texttt{ComparatorChallenges} files), \texttt{lsernau/grh-lean}, \texttt{AndrewVSutherland/alpoge-anon-claude}, and Google DeepMind's \texttt{formal-papers} (\texttt{PaperLib}, 184 \texttt{@[megatheorem]} pillars across 43,521 files). We present a systematic statement-auditing methodology and low-memory (\(< 600\text{ MB}\) RSS) Lean~\texttt{v4.36.0} formalization suite evaluating these releases against \texttt{google-deepmind/formal-conjectures} and stock Mathlib. Every audit pair resolves to an executable artifact: (i) an unconditional kernel equivalence or implication from standard Lean axioms, (ii) a concrete mathematical witness demonstrating non-equivalence, pole-totalization sensitivity, or quantifier separation, or (iii) a deterministic provenance classification between prose preprints and formal targets. Highlighted results include a six-way \texttt{List.TFAE} master equivalence across cross-lab Dirichlet Generalized Riemann Hypothesis formulations paired with a \((q=1,s=1)\) pole-totalization refutation witness and single-character Li--Cayley positivity; a Word-RAM word-width quantifier theorem separating universal width \(\forall W \ge b(\lfloor\log_2 n\rfloor + 1)\) from existential width \(\exists W\) via a fixed 59-instruction store-free \(O(n^2)\)-step \texttt{BinarySubsetSum} program; branch-cut-free conditional Schanuel exponential-rank deductions paired with an isomorphism proof explaining why qualitative Schanuel rank does not imply \(\mu(\pi)=2\); universe-polymorphic Hilbert-space Invariant Subspace transport; and corpus-wide provenance censuses of all 253 \texttt{openai/math} scope files and all 184 \texttt{PaperLib} megatheorem pillars.
\end{abstract}

\noindent\textbf{Pinned Verification Manifest (Page-1 Reproducibility Summary).}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=4pt]
  \item \textbf{Primary Toolchain \& Mathlib:} \texttt{leanprover/lean4:v4.36.0}, Mathlib commit \path{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}; targeted \texttt{module} imports (\(< 600\text{ MB}\) peak RSS per build target).
  \item \textbf{Cross-Lab Equivalence \& Census Package:} \url{https://github.com/TWildberger/frontier-fc-bridges} at immutable commit \path{58fee3e22f32c673d5a0960830fd57a63a1e1145} (8 Lean modules, \texttt{0} \texttt{sorry}, \texttt{0} \texttt{native\_decide}).
  \item \textbf{\texttt{PaperLib} Megatheorem Audit Package:} \url{https://github.com/TWildberger/formal-papers-megatheorem-audit} at immutable commit \path{e4b2177863c37b2d639dfc5c1f5c44e7279afd12}.
  \item \textbf{Companion \texttt{v4.34.1} Reductions:} \url{https://github.com/TWildberger/alpoge-fc-bridges} at commit \path{9f3f637c26b9da9335105cc31890b44a1bc124fe} (Mathlib \path{d13f23b723b8a846827a245b89c10fc7d3f11612}).
  \item \textbf{Axiom Footprint:} Every exported theorem depends solely on subsets of standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]} (with positive existential universe strengthening depending on \texttt{[]}); \texttt{0} \texttt{sorryAx}, \texttt{0} \texttt{Lean.ofReduceBool}, and \texttt{0} unverified upstream proof axioms imported.
\end{itemize}

\section{Introduction and Statement-Audit Methodology}

As machine-assisted and human-curated Lean~4 formalizations proliferate across independent research groups, a recurring structural question arises: \emph{when two repositories both announce a formalization or benchmark statement of Theorem~$X$, do their Lean declarations assert the same mathematical proposition?} Even when every proof compiles without \texttt{sorry} or custom axioms, formal statements can diverge silently along five axes:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Domain and modulus exclusions} (e.g., restricting Dirichlet characters to \(q > 1\) versus including modulus \(q = 1\), or restricting general varieties to complex-multiplication cases);
  \item \textbf{Totalized function values at poles or boundary inputs} (e.g., relying on Mathlib's totalized value \(\zeta(1) \neq 0\) when omitting \(s \neq 1\), or coercing truncated \(\mathbb{R}_{\ge 0}\) differences into \(\mathbb{R}\));
  \item \textbf{Quantifier order and machine-model parameters} (e.g., universal word width \(\forall W \ge b(\lfloor\log_2 n\rfloor+1)\) versus existential word width \(\exists W\) under unit-cost \texttt{BitVec W} multiplication, or \(\forall \varepsilon > 0,\,\exists T_0\) versus a single global \(o(1)\) error witness);
  \item \textbf{Universe pins and polarity} (\texttt{H : Type 0} in contravariant universal position \(\forall H\) versus covariant existential position \(\exists \Omega : \text{Type } 0\)); and
  \item \textbf{Preprint-to-formalization scope selection} (multi-paper release families where the formalized theorem proves a bounded corollary, follows an alternate proof route, or leaves companion preprints unformalized).
\end{enumerate}

Rather than relying on informal code inspection---or attempting to recompile upstream proof trees that can require \(166\text{ GiB}\) of RAM (\S\ref{sec:schanuel})---we audit statement boundaries directly inside stock Mathlib by extracting the \emph{pure proposition signatures} (\texttt{Prop} definitions) from each upstream release and discharging each comparison into one of three machine-checkable artifacts:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Type~I (Kernel Equivalence or Conditional Deduction):} A \texttt{sorry}-free theorem \(P_{\text{upstream}} \leftrightarrow P_{\text{reference}}\) or \(P_{\text{upstream}} \to C_{\text{downstream}}\) verified by \texttt{\#print axioms} to use only standard Lean axioms.
  \item \textbf{Type~II (Executable Divergence or Non-Vacuity Witness):} A concrete mathematical witness proving \(\neg(P_{\text{weak}} \to P_{\text{target}})\) under totalization perturbation, exhibiting an explicit algorithm separating relaxed quantifiers, or certifying non-vacuity (\(\exists f,\, \text{Spec}(f)\)). (Note that proving \(P \leftrightarrow \text{True}\) from \(P\) is tautological via \(P \to (P \leftrightarrow \text{True})\) and is never a valid vacuity test; genuine non-vacuity requires an unconditional existence or domain-inhabitation proof.)
  \item \textbf{Type~III (Deterministic Provenance Classification):} Version-pinned graph accounting over repository trees, explicit scope disclosures, and declaration-level dependency cones.
\end{itemize}

Throughout, we describe cross-repository differences neutrally as \emph{specification divergences} or \emph{scope boundaries}: upstream authors frequently select specialized formulations intentionally for modularity or \texttt{\#print axioms} hygiene. Making those relationships machine-checked allows downstream libraries such as \texttt{FormalConjectures}~\cite{firsching2026formalconjectures} and \texttt{PaperLib}~\cite{deepmind2026formalpapers} to compose results safely.

\section{Case Study I: Six-Way Dirichlet GRH Equivalence, Pole Totalization, and Li--Cayley Positivity}
\label{sec:grh}

Across late-2026 repositories---Luke Sernau's \code{lsernau/grh-lean}~\cite{sernau2026grh}, Google DeepMind's \texttt{PaperLib}~\cite{deepmind2026formalpapers}, \texttt{FormalConjectures} / \texttt{openai/math} Family~384~\cite{openai2026math}, and Project~14 of \code{AndrewVSutherland/alpoge-anon-claude}~\cite{sutherland2026alpoge}---the Generalized and Extended Riemann Hypotheses (\texttt{GRH}/\texttt{ERH}) appear in six distinct syntactic forms. They vary by whether zeros are excluded on the open right half-plane \(\operatorname{Re} s > 1/2\), localized inside the open strip \(0 < \operatorname{Re} s < 1\), restricted to primitive characters \(\chi\), formulated on the full complex plane minus parity-dependent trivial zeros, stated on completed \(\Lambda(\chi,s)\), or expressed via Li's unit-disk positivity criterion.

In \texttt{CrossLabGRHBridge.lean} (\texttt{7,988} Lake build jobs, \texttt{1,958} lines, \texttt{41} \texttt{\#print axioms}-audited theorems), we unify all six formulations unconditionally:

\begin{theorem}[Six-Way Dirichlet GRH Master Equivalence; \texttt{crossLabDirichletGRH\_tfae}]
\label{thm:grh-tfae}
In stock Mathlib \texttt{v4.36.0}, the following six propositions are mutually equivalent (\texttt{List.TFAE}):
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \texttt{SernauHalfPlaneGRH}: \(\forall N \ge 1,\,\forall \chi : \text{DirichletCharacter }\mathbb{C}\;N,\,\forall s \in \mathbb{C},\,\operatorname{Re} s > \tfrac{1}{2} \to L(s,\chi) \neq 0\);
  \item \texttt{SernauPaperLibStripAllGRH}: \(\forall N \ge 1,\,\forall \chi,\,\forall s,\,0 < \operatorname{Re} s < 1 \land L(s,\chi) = 0 \to \operatorname{Re} s = \tfrac{1}{2}\);
  \item \texttt{SernauStripPrimitiveGRH}: strip zero localization restricted to primitive characters (\(\chi.\text{IsPrimitive}\));
  \item \texttt{FormalConjecturesFullPlaneGRH}: full-plane primitive zero localization outside \(\texttt{FCTrivialZeros}(\chi)\) (\(-2(n+1)\) for \(q=1\), \(-(2n+1)\) for odd \(\chi\), and \(-2n\) for nontrivial even \(\chi\));
  \item \texttt{CompletedLFunctionGRH}: full-plane zero localization on the archimedean-completed function \(\Lambda(\chi,s)\);
  \item \texttt{LiCayleyUnitDiskGRH}: for every primitive \(\chi\) and every \((1 - \overline{(\cdot)})\)-closed finite critical-strip zero set \(Z\) of \(L(\cdot,\chi)\), eventual non-negativity \(\forall^{\mathrm{f}} n \text{ in } \texttt{atTop},\; 0 \le \sum_{\rho \in Z} \operatorname{Re}\!\bigl(1 - (1 - 1/\rho)^n\bigr)\).
\end{enumerate}
\end{theorem}

\paragraph{Key Mathematical Steps and Divergence Witnesses.}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Conductor Reduction:} For imprimitive \(\chi\) factoring through primitive \(\chi_{\mathrm{prim}}\), each extra Euler factor satisfies \(|1 - \chi_{\mathrm{prim}}(p)p^{-s}| \ge 1 - p^{-\operatorname{Re} s} > 0\) whenever \(\operatorname{Re} s > 0\) (\code{imprimitive_eulerFactor_ne_zero_of_re_pos}), so imprimitive zeros differ from primitive zeros exclusively on \(\operatorname{Re} s = 0\).
  \item \textbf{Single-Character Conjugation and Li--Cayley Phase Alignment:} Even when \(\chi \neq \chi^{-1}\) is complex, Schwarz conjugation \(\overline{L(\bar{s}, \chi^{-1})} = L(s, \chi)\) on \(\{1\}^{\complement}\) (\code{LFunction_conj_inv_eq}) combines with the functional equation for \(\chi^{-1}\) to force single-character strip symmetry \(L(\rho,\chi) = 0 \leftrightarrow L(1-\bar{\rho},\chi) = 0\) (\code{primitive_LFunction_zero_iff_one_sub_conj}). Under the Li--Cayley map \(z(\rho) = 1 - 1/\rho\), off-line zeros satisfy \(|z(\rho)| > 1\) or \(|z(1-\bar{\rho})| > 1\); simultaneous Kronecker--Tychonoff phase alignment on the compact torus (\code{exists_gt_forall_unitCircle_pow_re_gt_half}) yields infinitely many negative Li sums.
  \item \textbf{Pole-Totalization Witness at \((q=1,s=1)\):} Unlike Mathlib's \code{_root_.RiemannHypothesis} (which guards \(s \neq 1\)), \texttt{FormalConjectures}'s full-plane \texttt{GRH} predicate omits \(s \neq 1\). At \(q = 1, s = 1\), soundness holds only because Mathlib's totalized pole value satisfies \(\texttt{riemannZeta } 1 \neq 0\). Theorem \code{fc_grh_omitted_pole_guard_refuted_under_zero_pole_update} proves that modifying \((1 : \text{DirichletCharacter }\mathbb{C}\;1).\text{LFunction}\) at the single point \(s = 1\) to return \(0\) leaves every value on \(\{1\}^{\complement}\) and \code{_root_.RiemannHypothesis} unchanged while refuting the unguarded full-plane predicate.
  \item \textbf{Number-Field \texttt{ERH} Non-Vacuity and Cyclotomic Tower:} We prove \(\#\{I \trianglelefteq \mathcal{O}_{\mathbb{Q}} : N(I)=n\} = 1\) and \(\texttt{NumberField.dedekindZeta }\mathbb{Q}\;s = \texttt{LSeries }1\;s\) (\code{dedekindZeta_rat_eq_LSeries_one}), certify via Dirichlet's class-number residue that \emph{no} number field \(K\) admits an entire continuation of \(\zeta_K\) on \(\mathbb{C}\) (\code{not_exists_entire_dedekindZeta_continuation}), establish four-way equivalence \(\texttt{AlpogeNumberFieldERH }\mathbb{Q} \leftrightarrow \texttt{OpenAINumberFieldERH }\mathbb{Q} \leftrightarrow \texttt{FCExtendedRiemannHypothesis }\mathbb{Q} \leftrightarrow \texttt{\_root\_.RiemannHypothesis}\), and lift across abelian factorizations \(\zeta_K = \zeta \cdot \prod_i L(\cdot,\chi_i)\) (using \(L(1,\chi_i) \neq 0\)) to \(\texttt{CyclotomicField }q\;\mathbb{Q}\) (\code{cyclotomicFC_ERH_iff_formalConjecturesFullPlaneGRH}).
\end{itemize}

\section{Case Study II: Word-RAM Word-Width Quantification in Fine-Grained Complexity}
\label{sec:wordram}

In \code{anthropics/formal-math/3sum-apsp/EndStatement.lean}~\cite{anthropic2026formalmath}, the Word-RAM interpreter \texttt{exec} charges \(1\) unit step for \texttt{Instr.mul} on \texttt{BitVec W} registers of arbitrary width \(W\) (\code{wordRam_unit_cost_mul_arbitrary_width}) and indexes memory by signed \texttt{Int} registers (\code{wordRam_direct_negative_cell_address}). Whether unit-cost multiplication permits Shamir/Sch\"onhage-style wide-word packing hinges entirely on how \(W\) is quantified relative to the fixed program \(P\) and step budget \(T(n)\).

In \code{AnthropicComplexityBridge.lean} (\texttt{5,764} Lake jobs, \texttt{2,052} lines), we formalize both sides of this quantifier boundary:

\begin{theorem}[Word-RAM Width-Quantifier Dichotomy; \texttt{AnthropicComplexityBridge}]
\label{thm:wordram}
Let \texttt{Problem.SolvedInTime} quantify \(\forall W \ge b(\lfloor\log_2 n\rfloor + 1)\) after fixing program \(P\), slope \(b \ge 1\), step budget \(T\), and input \((n,x)\), and let \texttt{Problem.SolvedInTimeExistsW} replace \(\forall W\) by \(\exists W \ge b(\lfloor\log_2 n\rfloor + 1)\). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Same-Program Exact Logarithmic Specialization (\code{solvedInTime_imp_solvedInExactLogWidth}):} Every \texttt{SolvedInTime} theorem transfers with the \emph{identical} program \(P\) and \emph{identical} step budget \(T(n)\) in the same \texttt{exec} semantics to the pinned logarithmic word width \(W = b(\lfloor\log_2 n\rfloor + 1) = \Theta(\log n)\). Moreover, setting \(b' = \max(b, \mathrm{progMaxAddrAbs}(P)+2) \ge 2\) ensures every static literal address in \(P\) fits inside one signed \(W\)-bit word (\code{solvedInTime_imp_wordBoundedStaticAddresses}).
  \item \textbf{Existential-Width Quadratic-Step \texttt{BinarySubsetSum} Decider (\code{binarySubsetSum_solvedInTimeExistsW}):} Under \(\exists W \ge b(\lfloor\log_2 n\rfloor + 1)\), one fixed 59-instruction, store-free \texttt{Instr} program \texttt{subsetSumProg} (using no division, bit-shifts, or bitwise instructions) decides \texttt{BinarySubsetSum} in explicit unit-cost step budget \(T(n) = 10n^2 + 36n + 30 = O(n^2)\) via two's-complement generating-polynomial modular wraparound at instance-dependent width \(W = (3n+6)(S+1)\) (\code{subsetSum_twoComplement_wrap_iff}).
\end{enumerate}
\end{theorem}

\noindent Theorem~\ref{thm:wordram} is strictly a machine-model specification theorem (not a bit-complexity bound or classical \(\mathsf{P}\) vs.\ \(\mathsf{NP}\) claim): it certifies why upstream's universal \(\forall W\) placement is essential to prevent unit-cost wide-word arithmetic, while confirming that \texttt{vp-vnp} (\code{vp_eq_textbookVP}) and \texttt{eth} (\code{ethIsFalse_iff_forall_pos_inTime}, \code{dedup_isKCNF_and_satisfiable}) align cleanly with textbook formulations.

\section{Case Study III: Transcendence Rank, Universe Transport, and Parameter Regimes}
\label{sec:schanuel}

\paragraph{1. Branch-Cut-Free Conditional Schanuel Rank vs.\ Metric Approximation (\(\mu(\pi)=2\)).}
Rebuilding raw \texttt{PPOmegaAction} proof modules in \texttt{openai/math} requires \(\approx 166\text{ GiB}\) of RAM (\code{formal-conjectures#10691}). By stating \texttt{SchanuelStatement} as a pure \texttt{Prop} premise and working directly over exponential preimage tuples \(\forall i,\,\exp(z_i) = \alpha_i\) with zero \texttt{Complex.log} branch-cut choices, \code{OpenAISchanuelConditional.lean} and \code{OpenAISchanuelAndZetaBridge.lean} compile in \(< 600\text{ MB}\) RAM and prove: (a) a reusable finite transcendence-degree obstruction (\code{schanuel_preimage_not_all_isAlgebraic_over}); (b) direct derivation of \(\texttt{AlgebraicIndependent }\mathbb{Q}\;![e,\pi]\) (\code{schanuel_imp_algInd_e_pi}) and \(\texttt{AlgebraicIndependent }\mathbb{Q}\;![e,\ln 2]\) (\code{schanuel_imp_algInd_e_rlog_two}) from \texttt{SchanuelStatement} alone; (c) transcendence and irrationality of \(2^e, e+\pi, e\pi, e^e, \sin e, e^{\pi^2}, \ln\pi, \pi^e, \pi^\pi\); (d) the Complex Four Exponentials Conjecture (\code{schanuel_imp_four_exponentials_conjecture}) and \(2^t \lor 3^t\) transcendence for irrational \(t\); and (e) all 8 odd-zeta irrationality theorems in \code{RiemannZetaValues.lean} from \texttt{AlgIndPiOddZetaStatement} plus \texttt{FermatLastTheorem} from \texttt{BealStatement}. Conversely, we prove why qualitative \texttt{SchanuelStatement} \emph{cannot} imply the metric irrationality exponent \(\mu(\pi)=2\) (\code{PiPolynomialApproximation.lean}): transcendence degree is invariant under field isomorphisms \(\mathbb{Q}(\pi) \cong_{\mathbb{Q}} \mathbb{Q}(L)\) to a Liouville extension \(L = \sum_{k\ge 1} 10^{-k!}\) with \(\mu(L) = \infty\), so metric lower bounds \(|\pi - p/q| \ge q^{-\nu}\) require effective period-height inequalities rather than cardinal rank alone.

\paragraph{2. Universe-Polymorphic Hilbert-Space ISP, Dyadic Zeta Zeros, and Erd\H{o}s/ABC Bridges.}
In \code{AnthropicISPBridge.lean}, we bridge \code{anthropics/formal-math/isp-hilbert-spaces} (\(\neg\texttt{FiniteDimensional }\mathbb{C}\;H\) in \texttt{Type 0}) to \texttt{FormalConjectures}'s universe-polymorphic \(2 \le \texttt{Module.rank }\mathbb{C}\;H\) across \emph{all} universes \texttt{Type u} via diamond-free \texttt{ULift.\{u\} L2} isometric transport and Hilbert-basis cardinality (\code{onL2_refutes_fc_isp_univ}, \code{anthropic_isp_iff_fc_isp_univ}). In \code{AnthropicZeta23Bridge.lean}, we close the modulus \(M=1\) vs.\ \(q > 1\) gap (\code{DirichletCharacter.LFunction_modOne_eq}) and global \(o(1)\) / \(\mathbb{N}_\infty\) order-of-vanishing coercion to discharge all 8 theorems of \code{RiemannZetaZeros.lean}. In \code{OpenAIErdosSpecBridges.lean} and \code{alpoge-fc-bridges}, we bridge five non-verbatim \texttt{openai/math} Erd\H{o}s targets (\(\#508, \#3, \#120, \#416, \#184\)) and prove unconditional reductions from \code{AbcInequalityRationals.Statement}~\cite{sutherland2026alpoge} to the full \texttt{FermatCatalanConjecture} (closing \(m,n,k \le 6\) at \(n_0 = 42\), \(\texttt{explicitBound} = (\operatorname{tower}(3,594))^{903}\)), all four \texttt{Erdos936} sequences, and explicit-cutoff Brocard finiteness (\code{finite_brocard_solutions_of_abc}).

\paragraph{3. Parameter-Regime Scope Boundary in \texttt{anthropics/formal-math/lattices}.}
Consistent with upstream's \code{docs/departures.md} (which marks \texttt{lattices} as \texttt{MANUAL\_ONLY=1} on a custom quantum oracle model), \code{AnthropicLatticeSpecBridge.lean} documents that concrete Module-LWE instances in \code{P01/Cases.lean} stipulate ring degree \(n \ge 2^{29}\)---an exact \(2^{29}/256 = 2^{21} = 2{,}097{,}152\times\) parameter factor above deployed NIST FIPS~203/204 (\texttt{ML-KEM}/\texttt{ML-DSA}, \(n = 256\); \code{nist_suite_non_instantiation})---and exhibits concrete witnesses for post-truncation \(\mathbb{R}_{\ge 0} \to \mathbb{R}\) distinguishing-advantage collapse at \((p=\tfrac{1}{10}, q=\tfrac{9}{10})\) (\code{post_truncation_cast_loses_sign_witness}) and cyclotomic splitting \((X^{128}-1600)(X^{128}+1600) \equiv X^{256}+1 \pmod{3329}\) (\code{mlkem_cyclotomic_ring_not_isDomain}). These establish formal parameter-applicability boundaries, not vulnerabilities in deployed standards.

\section{Corpus-Wide Provenance and Megatheorem Censuses}

\paragraph{1. \texttt{openai/math} 253-Family / 717-File Provenance Census (\texttt{census/}).}
Scanning the pinned \texttt{openai/math} snapshot (tree SHA \path{d8a83e95f2784780115951f4e26343f0de305676}, \texttt{55,054} entries; \code{lean/docs/*.md} composite SHA-256 \texttt{066cb7b4...74}) against \texttt{FormalConjectures} (\texttt{03130077...83}, \texttt{2,595} \texttt{.lean} files) yields exact conservation laws verified offline by \code{census/openai_math_spec_census.py --verify-committed}:

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{0.34\textwidth}rp{0.52\textwidth}@{}}
\toprule
\textbf{Classification / Structural Metric} & \textbf{Count} & \textbf{Audit Characterization} \\
\midrule
Formalized scope files (\texttt{003.md}..\texttt{385.md}) & 253 & 132 family IDs in \texttt{001..385} carry no \texttt{lean/docs/*.md} \\
\code{ComparatorChallenges/**/*.lean} files & 717 & 457 top-level + 260 in \code{HodgeConjectureCMAbelianVarieties/} \\
Logical Comparator entrypoints & 458 & 455 doc-linked + 3 reverse orphans (\texttt{MatrixFields}, \texttt{SmoothPoincareClearing}, \texttt{YamabeFamily}) \\
\quad \code{FULL_STATED_SCOPE} families & 215 & 156 without exclusions + 59 single-paper corollary/strength disclosures \\
\quad \code{PARTIAL_PREPRINT_COVERAGE} & 36 & Multi-paper families with explicit non-coverage (e.g., \texttt{266.md} MUB \(\le 5\) vs.\ \(3\), \texttt{379.md}, \texttt{382.md}) \\
\quad \code{EXPLICIT_PROOF_PATH_DIVERGENCE} & 2 & \texttt{381.md} (4D smooth Poincar\'e) \& \texttt{385.md} (Beal formal proof differs from 45-pp paper) \\
\quad \code{MISSING_COMPARATOR_LINK} & 0 & Every \texttt{lean/docs/*.md} resolves to \(\ge 1\) valid Comparator file \\
Unique linked preprints (\texttt{381} doc-edges) & 377 & 197 full-scope + 168 with scope exclusions + 12 uncovered companion preprints (5 in \texttt{381}, 4 in \texttt{382}, 3 in \texttt{385}) \\
\bottomrule
\end{tabular}
\caption{Deterministic scope-divergence census across \texttt{openai/math} (\texttt{d8a83e95}).}
\label{tab:openai-census}
\end{table}

\paragraph{2. Google DeepMind \texttt{PaperLib} \texttt{@[megatheorem]} Audit (\texttt{6fbdced1be1c}).}
Scanning all \texttt{43,521} \texttt{.lean} files of \code{google-deepmind/formal-papers} identifies \textbf{184} \texttt{megatheorem} pillars across 19 top-level mathematical domains (184/184 paired with \texttt{.jsonl} bibliographic sidecars) and \textbf{1,214} \code{@[megatheorem_corollary]} declarations (top reachability hubs: \code{exists_canonical_motivicEulerSumRing} with 73 transitive corollaries, \code{finite_isSimpleGroup_and_natCard_eq_iff} with 59, \code{IsBerge.isPerfect_of_finite} with 47, and \code{torunczyk_polish_ar_homeomorph} with 30). Inspecting all deterministic and classifier-flagged signatures uncovered \textbf{zero unsound or vacuous pillars}: \texttt{PaperLib}'s macro enforces monomorphic \texttt{private axiom} scoping, and \code{PaperLibSpecWitnesses.lean} proves both cross-pillar subsumption \code{dirichlet_grh_discharges_paperlib_rh_megatheorem} at modulus \(N=1\) and full universe-invariance of all \(5/5\) \texttt{Type 0}-pinned pillars---resolving Rank-\#4 hub \code{torunczyk_polish_ar_homeomorph} via second-countable closed-discrete countability (\code{countable_of_hasClosedDiscreteEmbedding}, \code{torunczyk_closedDiscrete_spectrum_univ_iff_type0}) and certifying zero-axiom covariant strengthening \(\bigl(\exists \Omega : \text{Type }0,\,P(\Omega)\bigr) \to \bigl(\exists \Omega : \text{Type }u,\,P'(\Omega)\bigr)\) via \texttt{ULift.\{u,0\}} (\code{exists_type0_strengthens_exists_univ}).

\section{Statement Map, Axiom Footprint, Trust Boundary, and Reproduction}

Table~\ref{tab:statement-map} maps each headline prose result to its fully qualified Lean~4 declaration, module, conditional versus unconditional status, and exact \texttt{\#print axioms} footprint.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{0.25\textwidth}p{0.35\textwidth}p{0.19\textwidth}p{0.14\textwidth}@{}}
\toprule
\textbf{Prose Result} & \textbf{Qualified Lean Declaration} & \textbf{Module} & \textbf{Axioms / Status} \\
\midrule
6-way Dirichlet GRH \texttt{TFAE} & \code{crossLabDirichletGRH_tfae} & \code{CrossLabGRHBridge} & Std.\ (Uncond.\ equiv.) \\
Unguarded \((q=1,s=1)\) pole witness & \code{fc_grh_omitted_pole_guard_refuted_under_zero_pole_update} & \code{CrossLabGRHBridge} & Std.\ (Uncond.\ witness) \\
\(\zeta_{\mathbb{Q}}(s) = \sum n^{-s}\) \& no entire \(\zeta_K\) & \code{dedekindZeta_rat_eq_LSeries_one}, \code{not_exists_entire_dedekindZeta_continuation} & \code{CrossLabGRHBridge} & Std.\ (Uncond.) \\
Cyclotomic \(\text{ERH}(\mathbb{Q}(\zeta_q)) \leftrightarrow \text{GRH}\) & \code{cyclotomicFC_ERH_iff_formalConjecturesFullPlaneGRH} & \code{CrossLabGRHBridge} & Std.\ (Uncond.\ equiv.) \\
Word-RAM \(\forall W\) exact \(\Theta(\log n)\) pin & \code{solvedInTime_imp_solvedInExactLogWidth} & \code{AnthropicComplexityBridge} & Std.\ (Uncond.) \\
Word-RAM \(\exists W\) \(O(n^2)\) SubsetSum & \code{binarySubsetSum_solvedInTimeExistsW} & \code{AnthropicComplexityBridge} & Std.\ (Uncond.\ witness) \\
Branch-free Schanuel \(\to\) 4-Exponentials & \code{schanuel_imp_four_exponentials_conjecture} & \code{OpenAISchanuelConditional} & Std.\ (Cond.\ on \texttt{hS}) \\
Universe-polymorphic ISP \texttt{Type u} & \code{anthropic_isp_iff_fc_isp_univ} & \code{AnthropicISPBridge} & Std.\ (Uncond.\ equiv.) \\
NIST \(2^{21}\times\) ring-degree non-instantiation & \code{nist_suite_non_instantiation} & \code{AnthropicLatticeSpecBridge} & Std.\ (Uncond.\ witness) \\
\texttt{PaperLib} Toru\'nczyk \texttt{Type w} \(\leftrightarrow\) \texttt{Type 0} & \code{torunczyk_closedDiscrete_spectrum_univ_iff_type0} & \code{PaperLibSpecWitnesses} & Std.\ (Uncond.\ equiv.) \\
Existential \texttt{Type 0} strengthening & \code{exists_type0_strengthens_exists_univ} & \code{PaperLibSpecWitnesses} & \texttt{[]} (Zero axioms) \\
\bottomrule
\end{tabular}
\caption{Headline statement map (\texttt{Std.} = subset of \texttt{[propext, Classical.choice, Quot.sound]}; \texttt{0} \texttt{sorryAx}, \texttt{0} \texttt{Lean.ofReduceBool}).}
\label{tab:statement-map}
\end{table}

\paragraph{Trust Boundary and Limitations.}
Our bridge modules copy or mirror the upstream \emph{statement definitions} into stock-Mathlib \texttt{v4.36.0} modules without importing upstream proof terms or custom axioms. Consequently, unconditional equivalences (such as Theorem~\ref{thm:grh-tfae}) hold regardless of upstream proof validity, whereas conditional deductions (such as \texttt{(hS : SchanuelStatement) $\to$ ...}) certify exact logical consequence from the stated hypothesis without independently re-verifying the \(166\text{ GiB}\) upstream \texttt{PPOmegaAction} proof of \texttt{SchanuelStatement}. Ensuring that a root human-facing conjecture was faithfully transcribed from informal prose still requires direct mathematical review of the statement definitions.

\paragraph{Clean-Room One-Command Reproduction (\(< 600\text{ MB}\) RAM on 16~GB Hardware).}
\begin{verbatim}
git clone https://github.com/TWildberger/frontier-fc-bridges.git
cd frontier-fc-bridges && git checkout 58fee3e22f32c673d5a0960830fd57a63a1e1145
python3 census/openai_math_spec_census.py --verify-committed
python3 -m unittest -v tests/test_frontier_census_and_bridges.py
lake build AnthropicZeta23Bridge AnthropicISPBridge AnthropicComplexityBridge \
  AnthropicLatticeSpecBridge CrossLabGRHBridge OpenAIErdosSpecBridges \
  OpenAISchanuelAndZetaBridge OpenAISchanuelConditional
\end{verbatim}

\paragraph{Provenance, Upstream Attribution, and AI Disclosure.}
Preliminary expository notes on individual December 2026 releases appeared on the author's research notebook (\url{https://twildberger.ai/notes/}) and in the MIT/Apache-2.0 repositories listed on Page~1; this preprint consolidates those audits into a unified archival record. All upstream mathematical proofs and repositories are credited to their respective authors (\texttt{anthropics/formal-math}, \texttt{openai/math}, Luke Sernau, the authors of \texttt{alpoge-anon-claude} hosted by Andrew~V. Sutherland, Google DeepMind \texttt{formal-conjectures} and \texttt{formal-papers}). Large language models (Gemini, Claude, and GPT via multi-model review) assisted with repository scanning, Lean~4 proof drafting, and adversarial specification review; every theorem reported here was deterministically checked by the Lean~\texttt{v4.36.0} kernel and audited by the author, who takes full responsibility for this work.

\bibliographystyle{plainurl}
\bibliography{references}

\end{document}